\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{144D64}
\definecolor{weak}{HTML}{9E3B1F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Low-frequency spin spectral weight in the bond-disordered Kitaev honeycomb model},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={Kitaev honeycomb model, bond disorder, spin spectral measure, plaquette flux, replica overlap, free energy fluctuations}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25468688}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\id}{\mathbf 1}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Low-frequency spin spectral weight in the\\bond-disordered Kitaev honeycomb model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
How much of a local spin excitation lies at small, strictly positive energies
above the ground state of a disordered Kitaev honeycomb magnet?
Suppose the real bonds are independent and identically distributed with
$\Prob(|J|\le t)\asymp t^a$ near zero, $a>0$.
At each sufficiently small scale $t$, with probability at least
$1-\exp(-cNt^{2a})$ on a large $N$-site torus, at least $cNt^{2a}$ sites
have three quarters or more of their Pauli $z$ spectral weight in
$[\kappa t,6t]$ for every ground state. The constants $c,\kappa$ are positive.
When five hexagon bonds are near a common nonzero value and the outgoing
bonds satisfy local bounds, the face flux and the sign of that common
value determine the sign of the weak sixth bond's exchange expectation
in a sector minimizer.
The resulting flux reversals give a binomial count of states and a lower
bound proportional to $T^{2a}$ on the low-temperature entropy per spin
above ground degeneracy in the large-volume limit.
For independent atomless bonds, almost surely each energy eigenspace has
definite face fluxes and the equal-time replica overlap concentrates
around zero in every stationary state.
If these bonds share a law with zero in its support and finite second
moment, the centered total free energies at distinct fixed temperatures,
possibly including zero, have a nonsingular joint Gaussian limit after
division by the side length.
\end{abstract}

\section{Spin excitations above the physical ground energy}

A spin in Kitaev's honeycomb model \cite{Kitaev} changes two plaquette
fluxes. In a disordered sample one has to find the energy cost of this
change starting from the fluxes that minimize the energy. There is a
second difficulty even when the spin almost commutes with the Hamiltonian.
The spin could map one ground vector to another. A low-energy trial
vector alone would then say little about absorption at positive frequency.

We resolve both difficulties locally. We select hexagons on which
reversing one flux costs between $\kappa t$ and $3t$ in minimum energy,
independently of the other selected fluxes. The estimate applies to the
full spin Hilbert space. It requires no prescription for the unselected
fluxes or the fermion parity in a Majorana representation.

\subsection{Model and spectral window}

Write $n=L^2$ and $N=2n$. A cell $r\in(\Z/L\Z)^2$ has sites $A_r,B_r$.
The $z,x,y$ bonds from $A_r$ end at $B_r,B_{r+e_1},B_{r+e_2}$,
respectively, where $e_1,e_2$ are the coordinate vectors. We take
$L\ge4$. With Pauli matrices $\sigma^\alpha$ and bond color $\alpha(e)$,
put
\[
 B_e=\sigma_i^{\alpha(e)}\sigma_j^{\alpha(e)}\quad(e=ij),\qquad
 H=-\sum_e J_e B_e\quad\text{on }(\mathbb C^2)^{\otimes N}.
\]
All couplings are real. Set $\hbar=k_B=1$. Write $E_0$ for the lowest
eigenvalue of $H$, $d$ for its multiplicity, and
$D(I)=\Tr\id_I(H-E_0)$ for the number of levels in an excess-energy
interval $I$, counted with multiplicity. For any density matrix $\rho$
supported on the ground space, define the probability measures
\[
 \mu_i(I)=\Tr\big(\rho\,\sigma_i^z\id_I(H-E_0)\sigma_i^z\big),
 \qquad \bar\mu=\frac1N\sum_i\mu_i .
\]
In a pure state $\psi$, $\mu_i(I)$ is the squared norm of the projection
of $\sigma_i^z\psi$ onto this energy interval. Write $S(T)$ for the
von Neumann entropy of $e^{-H/T}/\Tr e^{-H/T}$, with natural logarithms.

\begin{theorem}[Positive spin frequencies]\label{th:window}
Suppose the bonds are independent and identically distributed, with
\begin{equation}\label{eq:law}
 A u^a\le p(u)\le B u^a,\qquad p(u)=\Prob(|J|\le u)
 \qquad(0<u\le u_0)
\end{equation}
for $0<A\le B<\infty$ and $a,u_0>0$.
There exist $c,\kappa,t_0>0$ depending only on the law and these bounds
such that the following holds whenever radius-five neighborhoods agree
with the infinite honeycomb lattice.
For each $0<t\le t_0$, put $m=\lceil cNt^{2a}\rceil$.
With probability at least $1-e^{-cNt^{2a}}$, all the following hold.
\begin{itemize}
\item There are $m$ distinct sites $i$ at each of which, for every
ground state,
\[
 \mu_i([\kappa t,6t])\ge\tfrac34 .
 \qquad\text{Consequently}\qquad
 \bar\mu([\kappa t,6t])\ge\tfrac34 ct^{2a}.
\]
\item For every $1\le k\le m$,
\[
 D([\kappa kt,3kt])\ge d\binom{m}{k},
 \qquad D((0,3mt])\ge d(2^m-1).
\]
\item For every $T>0$,
\[
 S(T)-\log d\ \ge\ m\log(1+e^{-3t/T}).
\]
\end{itemize}
\end{theorem}

Thus the first strictly positive excitation is at most $3t$ on this event.
The probability tends to one even along a deterministic sequence of
shrinking scales with $Nt^{2a}\to\infty$. The exponent counts two
independent small bonds. We make no optimality claim for it.
Section~\ref{sec:count} gives the consequences for large volumes,
including a bound on the mass in $(0,\omega]$ of any weak limit of the
averaged measures.

\paragraph{Relation to spin response in disordered samples.}
Zschocke and Vojta \cite[Secs.~VII--VIII, Figs.~4 and~7]{ZV} computed
local flux costs relative to a flux-free configuration. Negative costs
can occur, so the starting configuration matters. Nasu and Motome
\cite[Secs.~IV.A and VI, Figs.~2--3]{NM} reported finite-temperature
numerical evidence for softening of flux excitations and closure of
the spin gap. Knolle, Moessner and Perkins \cite[Eqs.~(4)--(8)]{KMP}
studied random Majorana hopping with bond and flux disorder and an
adiabatic treatment of the spin response. Ronquillo
\cite[Eq.~(8) and Fig.~4]{Ron} distinguishes an ensemble of frozen
flux sectors, which admits downward transitions, from the global
ground state.

An especially close physical proposal is the rare-cluster mechanism of
Dantas and Andrade \cite[p.~3, \emph{Griffiths-like response}]{DA}.
They relate weak boundaries and the hybridization of edge modes to a
power law in the Majorana density of states and estimate low-energy
response and entropy. Our bound concerns matrix elements of a physical
spin and gives a positive lower endpoint for the frequency window.
The distinction matters because an eigenvalue count alone leaves those
matrix elements undetermined.

Movassagh's isolation argument for random local Hamiltonians
\cite[Assumption~1 and Theorem~1]{Mov} gives another perspective on
small gaps. Here each exchange has two doubly repeated eigenvalues
determined by one parameter, outside the continuous joint eigenvalue
hypothesis there. Exact ring energies also appear in the
flux-conditioned extension of Wang and Chen
\cite[Eq.~(37) and Fig.~4]{WC}, where the model can split into
independent rings. In Section~\ref{sec:ring} we use a nearly open ring
embedded in the original Hamiltonian. The key is to control the sign
of a single bond expectation in the minimizing state even when the
ring remains entangled with its exterior.

\subsection{Flux selection rules and the replica overlap}

For a face $h$, define $W_h$ as the product of the six bond operators
$B_e$ around $h$, first the three odd and then the three even bonds in
cyclic numbering. Its sign convention is fixed by this order.
Section~\ref{sec:ring} verifies that the $W_h$ are commuting Hermitian
involutions conserved by $H$. For two independent replicas with density
matrix $\rho\otimes\rho$ in the same sample, let
\[
 Q=\frac{1}{3N}\sum_{i,\alpha}\sigma_i^\alpha\otimes\sigma_i^\alpha .
\]
Write $\langle\cdot\rangle$ and $\Prob_\rho$ for expectation and spectral
probability in the product state.

\begin{theorem}[Stationary states and overlap]\label{th:overlap}
For arbitrary bonds and every $\rho$ commuting with all $W_h$, including
all Gibbs states and the normalized ground projector,
\[
 \langle Q\rangle=0,\qquad
 \frac1{3N}\le\langle Q^2\rangle\le\frac4{9N},\qquad
 \Prob_\rho(|Q|\ge u)\le 2e^{-3Nu^2/46}\quad(u>0).
\]
For independent atomless bonds, almost surely each $W_h$ is scalar on
each energy eigenspace. The bounds then hold simultaneously for every
stationary state $[\rho,H]=0$, including every pure ground state.
For such samples, at fixed $L$ and for every stationary state,
\[
 \lim_{s\to\infty}\frac1s\int_0^s
 \Tr\big(\rho\,\sigma_i^\alpha(v)\sigma_i^\alpha\big)\,dv=0,\qquad
 \sigma_i^\alpha(v)=e^{ivH}\sigma_i^\alpha e^{-ivH}.
\]
\end{theorem}

The two-spin selection rule goes back to Baskaran, Mandal and Shankar
\cite[Eq.~(17)]{BMS} and is used explicitly for disordered bonds by
Nasu and Motome \cite[after Eq.~(26)]{NM}. See also Wang, Huang and
Yip \cite[Eqs.~(4)--(5), arXiv v1]{WHY} for the organization of allowed
Pauli strings. Extending the rule to coherent states inside degenerate
energy levels requires care. For instance, at $H=0$ a fully polarized
state is stationary and gives $\langle Q\rangle=1/3$.
In Section~\ref{sec:generic} we return to the ring to separate the spectra
for opposite flux signs almost surely. This also gives a qualitative
excitation count for atomless laws without the power bounds
\eqref{eq:law}.

\subsection{Fluctuations of the total energy}

A separate question concerns the fluctuations between samples of the
energy from which we measure the excitations. For a Hamiltonian $K$, set
\[
 F_\beta(K)=-\beta^{-1}\log\Tr e^{-\beta K}\quad(0<\beta<\infty),
 \qquad F_\infty(K)=\min\operatorname{spec}K .
\]
For distinct $\beta_1,\ldots,\beta_q\in(0,\infty]$ fixed throughout the
volume limit, write $F=(F_{\beta_j}(H))_{j=1}^q$.

\begin{theorem}[Joint disorder fluctuations]\label{th:clt}
Suppose the couplings are independent with a common atomless law,
$0$ belongs to its support, and $\E J^2<\infty$. There is $c_*>0$
independent of $L$ such that
\[
 c_*I_q\preceq L^{-2}\Cov(F)\preceq 3q\Var(J) I_q .
\]
There is a positive definite matrix $\Sigma$ such that
\[
 \frac{F-\E F}{L}\ \xrightarrow{\ \mathrm{law}\ }\ \mathcal N(0,\Sigma),
 \qquad
 \norm{L^{-2}\Cov(F)-\Sigma}
 =O\big((\log(2+\log L))^{-1/2}\big).
\]
The centering and covariance use the disorder law on the finite torus.
\end{theorem}

Wehr and Aizenman \cite[Lemma~4.1 and Sec.~5.2]{WA} developed a block
projection method for lower variance bounds and asked about Gaussian
fluctuations of extensive functions. Chatterjee
\cite[Theorems~1.1--1.2]{Chat} proved a free energy central limit theorem
for the classical ferromagnetic random-field Ising model. In the quantum
rounding argument of Aizenman, Greenblatt and Lebowitz
\cite[Eqs.~(5.5)--(5.7) and Proposition~VII.1]{AGL}, a conditional
response has a consistency property under restriction to subboxes.
For the full torus energy, simply cutting the periodic bonds costs
order $L$ in the expected norm bound, already the fluctuation scale.
We control the variance of the cutting error by a multiscale martingale
argument in Appendix~\ref{app:tiles}. Section~\ref{sec:dimer} gives the
model-specific lower bound. The response of a nearly isolated dimer
distinguishes every linear combination of the temperatures.

\section{How a weak bond selects a flux}\label{sec:ring}

Take any nonzero point $sj$ in the support of the bond law, with
$s\in\{-1,1\}$ and $j>0$. Such a point exists by \eqref{eq:law}.
Put $K_e=sB_e$. Number the edges of a hexagon $h$ consecutively
from 1 to 6 so that edges 1 and 6 have colors $z$ and $x$ and meet
at $i$. Write $y$ for the outgoing bond at $i$.
The operator $U=\sigma_i^z$ changes the signs of $K_6$ and $K_y$
and commutes with every other bond. This explains why two weak bonds
suffice to bound the energy from above. To get a lower bound we need
information about the sign of $\langle K_6\rangle$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,font=\small]
\foreach \a/\n in {180/0,120/1,60/2,0/3,-60/4,-120/5}
  \coordinate (v\n) at (\a:1.65);
\foreach \a/\n in {120/1,60/2,0/3,-60/4,-120/5}
  \draw[gray, thick] (v\n) -- (\a:2.3);
\draw[ink,very thick] (v0)--node[above left]{$1$} (v1)
  --node[above]{$2$}(v2)--node[above right]{$3$}(v3)
  --node[below right]{$4$}(v4)--node[below]{$5$}(v5);
\draw[weak,very thick,dashed] (v5)--node[below left]{$6$}(v0)
  --node[above]{$y$}(-2.7,0);
\foreach \n in {0,...,5} \fill (v\n) circle (1.75pt);
\node[right] at (v0) {$i$};
\node at (0,0) {$W_h$};
\draw[ink,very thick] (3.0,.95)--(3.85,.95) node[right=5pt,black] {$|J_e-sj|\le r$};
\draw[gray,thick] (3.0,.3)--(3.85,.3) node[right=5pt,black] {$|J_e|\le r$};
\draw[weak,very thick,dashed] (3.0,-.4)--(3.85,-.4)
 node[right=5pt,black] {$\theta t<|J_6|\le t$};
\node[anchor=west] at (4.03,-1) {$|J_y|\le b\theta t/4$};
\end{tikzpicture}
\caption{The ring has five bonds close to a nonzero support point.
Only the two dashed couplings must shrink with $t$. The spin
$\sigma_i^z$ reverses those two bond operators. Its action on the
sixth bond reverses the flux of the marked face.}
\label{fig:ring}
\end{figure}

\subsection{The six-site calculation}

Adjacent ring bonds anticommute. Nonadjacent ones commute. The products
\[
 C=K_1K_3K_5,\qquad R=K_2K_4K_6,\qquad W_h=CR
\]
are commuting Hermitian involutions, central in the algebra generated
by the ring bonds. Indeed each bond has two neighbors in the opposite
triple. The sign $s$ cancels from $W_h$. At each vertex the two ring
Pauli factors multiply to $\pm i$ times the outgoing Pauli matrix, so
$W_h$ is, up to sign, the product of the six outgoing components on
the ring sites. Each outgoing bond commutes with it. Thus $W_h$
commutes with every $B_e$, hence with $H$ and all other face fluxes.
Also $UW_hU=-W_h$.

\begin{lemma}[Compression of the missing bond]\label{lem:compression}
Let $h_0=-j\sum_{\ell=1}^5 K_\ell$ on the six spins, and let $P$ be
its ground projector. Both signs of $W_h$ occur on the range of $P$.
For a constant $0<b\le1$,
\[
 P K_6 P=b W_h P .
\]
\end{lemma}

\begin{proof}
The joint eigenspaces of $K_1,K_3,K_5,W_h$ for each of the sixteen
sign assignments have dimension four. To see this, expand the joint
projector as a product of four factors $(I\pm K)/2$ and take its trace.
Each nonempty product of odd bonds is traceless. A product containing
$W_h$ retains an even bond factor at each vertex, possibly multiplied
by a Pauli matrix of another color, and is again traceless. Only the
identity contributes, giving $2^6/16=4$.

Fix $W_h=w$ and $C=o$. The odd signs $(u_1,u_3,u_5)$ now have product
$o$. The commuting involutions $K_2,K_4$ flip the first two and the
last two entries, respectively. Starting with an orthonormal basis for
one triple, transport it by $I,K_2,K_4,K_2K_4$ to the four triples.
For each starting basis vector the four images span an invariant copy
of dimension four. On it $K_2,K_4$ are permutations, the odd bonds
are diagonal, and $K_6=woK_2K_4$. This gives an orthogonal decomposition
for the whole ring algebra.

In each copy $h_0/j$ is the diagonal matrix with entries
$-(u_1+u_3+u_5)$ minus the adjacency matrix of a square. When $o=-1$
the diagonal is at least $-1$ and the adjacency norm is 2. Thus the
minimum is at least $-3$. For $o=1$, trial amplitudes $1,\varepsilon$
at the all-positive triple and one neighbor give quotient
\[
 \frac{-3-2\varepsilon+\varepsilon^2}{1+\varepsilon^2}<-3
 \qquad (0<\varepsilon<1/2).
\]
Only the copies with $o=1$ can minimize. In each such copy the lowest
vector is simple and strictly positive by Perron--Frobenius applied to
a sufficiently large scalar matrix minus $h_0/j$. In the common triple
ordering this normalized vector is the same for both $w$ and all
copies. Its expectation $b$ of the permutation $K_2K_4$ is positive
and at most one. Since $K_6$ preserves each copy, the compression
identity follows.
\end{proof}

\subsection{The ring in an arbitrary environment}

Let $g>0$ be the gap above the entire ground space of $h_0$. Choose
$0<\theta<1$ with $B\theta^a\le A/2$, then choose $\delta>0$ with
$3\sqrt{2\delta/g}\le b/2$. Choose $r,t_0\in(0,u_0]$ small enough that
$10r+2t_0\le\delta$. For $0<t\le t_0$ impose the conditions of
Figure~\ref{fig:ring},
\begin{equation}\label{eq:event}
\begin{aligned}
 |J_\ell-sj|&\le r &&(1\le\ell\le5),&
 \theta t&<|J_6|\le t,\\
 |J_e|&\le r &&\text{(five outgoing bonds other than $y$)},&
 |J_y|&\le b\theta t/4 .
\end{aligned}
\end{equation}

\begin{proposition}[Cost of one flux reversal]\label{prop:cost}
Select any family of faces satisfying \eqref{eq:event} with disjoint
vertex sets and disjoint incident edge sets. A sector specifies only
the signs of these face fluxes. At each selected face put
$w_*=\operatorname{sgn}(sJ_6)$ and $\kappa=b\theta/2$.
With the other selected signs fixed arbitrarily, changing the sign
from $w_*$ to $-w_*$ increases the sector minimum by at least
$\kappa t$ and at most $3t$. The spin $U$ interchanges those sectors
and $\norm{UHU-H}\le3t$.
\end{proposition}

\begin{proof}
All assignments occur because the selected fluxes act on disjoint
tensor factors and each has both signs. For one face decompose
$H=h_0+H_{\rm rest}+V$ with $H_{\rm rest}$ the sum of bonds disjoint
from the ring. By \eqref{eq:event},
\[
 \norm V\le10r+(1+b\theta/4)t\le\delta .
\]
Fix a sector with sign $w$ at this face and let $\psi$ be a unit minimizer.
Write $e_{\rm rest}$ for the minimum of $H_{\rm rest}$ subject to
the other selected signs. The product of a ring ground vector with
sign $w$ and a rest minimizer is an admissible trial state by
Lemma~\ref{lem:compression}. It costs at most
$\min\operatorname{spec} h_0+e_{\rm rest}+\delta$. Conversely,
$\langle H_{\rm rest}\rangle_\psi\ge e_{\rm rest}$, so
\[
 g\norm{(I-P)\psi}^2\le
 \langle h_0\rangle_\psi-\min\operatorname{spec}h_0\le2\delta ,
\]
where $P$ is extended by the identity. Put $\eta=\norm{(I-P)\psi}$.
Projecting the bra and ket in turn changes the expectation of $K_6$
by at most $2\eta$. The projected value is $bw(1-\eta^2)$, since
$P$ commutes with $W_h$. Thus
\[
 |\langle K_6\rangle_\psi-bw|\le 2\eta+\eta^2\le b/2.
\]

The spin $U$ commutes with the other selected fluxes. Its conjugation
difference is $2s(J_6K_6+J_yK_y)$, of norm at most $3t$. If
$w=-w_*$, the expectation bound just proved gives
\[
 \langle UHU-H\rangle_\psi
 \le -b|J_6|+2|J_y|\le-\kappa t .
\]
Testing with $U\psi$ in the preferred sector gives the lower bound
on the reversal cost. Applying the same unitary to a preferred
minimizer and using the norm estimate gives the upper bound.
\end{proof}

\section{Spectral weight, state counts and entropy}\label{sec:count}

\begin{proof}[Proof of Theorem~\ref{th:window}]
First suppose we have $m$ faces as in Proposition~\ref{prop:cost}.
The Hamiltonian is a direct sum over the selected signs. Correcting
one unfavorable sign at a time shows that every sector with $k$
unfavorable signs has minimum at least $E_0+\kappa kt$. In particular,
the entire ground space has all selected signs preferred.

For each selected site $i$ the image of a unit ground vector $\psi$
under $U=\sigma_i^z$ lies in a sector whose excess energies are at least
$\kappa t$. Moreover,
\[
 \int x^2\,d\mu_i(x)=\norm{(H-E_0)U\psi}^2
 =\norm{(UHU-H)\psi}^2\le9t^2 .
\]
At most $1/4$ of the mass lies above $6t$. The same conclusion holds
for all mixed ground states by linearity. This proves the assertion at
the selected sites and hence for the spatial average.

For a subset $I$ of $k$ selected faces, take the product $U_I$ of
their spins. It maps the full ground space isometrically into the
sector unfavorable exactly on $I$. Telescoping the conjugations gives
$\norm{U_I^*HU_I-H}\le3kt$. All unit vectors in this $d$-dimensional
image have Rayleigh quotient at most $E_0+3kt$. Min--max within the
sector therefore gives at least $d$ eigenvalues in the stated window.
Different subsets give orthogonal invariant spaces. This proves both
counts even if different windows overlap. Including the empty subset
gives the shifted partition function bound
\[
 Z_*=\Tr e^{-(H-E_0)/T}
 \ge d\sum_{k=0}^m\binom mk e^{-3kt/T}
 =d(1+e^{-3t/T})^m .
\]
The entropy equals $\log Z_*$ plus the Gibbs mean of $(H-E_0)/T$.
This proves the entropy bound.

It remains to produce the family of faces. Greedily select from the
$N/2$ faces, discarding those that share a vertex or an incident edge
with each choice. Each choice discards at most a fixed number by
bounded degree, leaving at least $\gamma N$ candidates for a geometric
constant $\gamma>0$. Fix a corner with incident ring colors $z,x$
on each. The events \eqref{eq:event} are independent, each of probability
\[
 \Prob(|J-sj|\le r)^5 p(r)^5
 \big[p(t)-p(\theta t)\big] p(b\theta t/4)\ \ge\ p_*t^{2a}
\]
for some $p_*>0$. Indeed the first two factors are positive constants,
and $p(t)-p(\theta t)\ge At^a/2$, even for laws with atoms.
If $X$ counts successes and $\lambda=\gamma N p_* t^{2a}$, then
$\E e^{-X}\le e^{-(1-e^{-1})\lambda}$. Taking $c=\gamma p_*/4$,
\[
 \Prob(X<m)=\Prob(X<\lambda/4)
 \le e^{-(1-e^{-1}-1/4)\lambda}\le e^{-\lambda/4}.
\]
Retain exactly $m$ successes on the complementary event.
\end{proof}

For any prescribed site the face through its $x,z$ bonds gives the
single-face estimate
$\E\mu_i([\kappa t,6t])\ge 3p_*t^{2a}/4$ for any measurable choice
of ground state. This uses the same event for every such choice.

\begin{corollary}[Large-volume bounds]\label{cor:limits}
Under Theorem~\ref{th:window}, couple the samples at different sizes
arbitrarily. For each fixed $0<T\le t_0$, almost surely,
\[
 \liminf_{L\to\infty}\frac{S(T)-\log d}{N}
 \ge c\log(1+e^{-3}) T^{2a}.
\]
For each fixed $0<u\le6ct_0^{2a+1}$, almost surely,
\[
 \liminf_{L\to\infty}\frac1N\log\frac{D((0,Nu])}{d}
 \ge c\log 2\left(\frac{u}{6c}\right)^{2a/(2a+1)} .
\]
Almost surely every weak subsequential limit $\nu$ of $\bar\mu$
along any ground state choices satisfies
\[
 \nu((0,\omega])\ge \tfrac34 c(\omega/12)^{2a}
 \qquad (0<\omega\le6t_0).
\]
\end{corollary}

\begin{proof}
At each fixed scale the failure probabilities sum over $L$. Take
$t=T$ for entropy. For the count take $t=(u/(6c))^{1/(2a+1)}$.
Then $3mt\le Nu/2+3t\le Nu$ eventually, and
$\log(2^m-1)\ge(m-1)\log2$. For the last assertion, intersect the
probability-one events of eventual success at all scales
$t=t_0 2^{-\ell}$, $\ell=0,1,\ldots$. For each one the closed interval
$[\kappa t,6t]$ retains at least the asserted lower bound on mass
under weak convergence by the closed-set inequality. Choose the
scale with $6t\le\omega<12t$. The interval excludes zero.
\end{proof}

The bound concerns integrated mass. It allows an atom at zero in a
limit and gives no pointwise density or real-time decay estimate.
The entropy estimate leaves the residual entropy undetermined.

\section{Generic flux separation and the overlap}\label{sec:generic}

\subsection{A specialization that separates opposite signs}

Fix a face $h$. The characteristic polynomials of the two restrictions
of $H$ to $W_h=\pm1$ have coefficients polynomial in the real bonds,
since fixed bases of the two subspaces suffice. Their resultant is a
polynomial that vanishes exactly when they have a common eigenvalue.
The use of one specialization to exclude a polynomial exceptional set
also appears in Keating, Linden and Wells
\cite[Sec.~4.2, Lemmas~1--2]{KLW} for spin chains. Here each restriction
can have repeated eigenvalues. We only need to separate the two signs.

Keep only the six ring bonds. The four-dimensional copies constructed
in Lemma~\ref{lem:compression} apply with $s=1$.
Write $o,d'$ for the signs of $B_1B_3B_5,B_2B_4B_6$, respectively,
so that $w=od'$. On a copy let $M=-\sum_{\ell=1}^6 J_\ell B_\ell$
and $p_j=\Tr M^j$ using the four-dimensional trace.
A word of ring bonds has zero trace unless the parities of the
multiplicities are constant on each alternating triple. Indeed, conjugation
by $B_\ell$ multiplies the word by $-1$ whenever its two neighbors
have opposite parities. For lengths two and four, the only allowed
pattern has all multiplicities even. Such a word reduces to $\pm I$
with sign fixed by the commutation relations. Hence $p_2,p_4$ are
independent of $o,d'$. Also $p_1=0$ and the two alternating triples
with their six permutations give
\[
 p_3=-24(oJ_1J_3J_5+d'J_2J_4J_6).
\]
Newton's identities now give
\[
 \det(xI-M)=x^4-\tfrac12 p_2 x^2-\tfrac13 p_3 x
             +\tfrac18 p_2^2-\tfrac14 p_4 .
\]
Opposite signs of $w$ mean exactly one of $o,d'$ differs. For nonzero
ring couplings the two quartics differ by a nonzero multiple of $x$,
so any common root must be zero. At $(6,1,1,1,1,1)$ the first term
of $M$ has least singular value 6 and the others have total norm at
most 5, excluding zero. The remaining spins merely repeat these
eigenvalues. This proves the resultant is nonzero as a polynomial,
whether or not the specialization belongs to the support of the law.

For independent atomless variables a nonzero polynomial vanishes with
probability zero. Indeed, write it as a polynomial in the last variable.
By induction one nonzero coefficient is almost surely nonzero on the
preceding variables, and the remaining finite root set has probability
zero by independence. Intersecting over faces and even countably many
sizes, almost surely $W_h$ is scalar on each energy eigenspace.
Every stationary state therefore commutes with every face flux.

\subsection{Selection and concentration}

A spin $\sigma_i^\alpha$ reverses the two fluxes bordering the incident
$\alpha$-bond, as follows from the outgoing Pauli description of $W_h$.
These unordered pairs identify bonds uniquely. Indeed index face $r$
by the cycle
\[
 A_r,\ B_{r+e_1},\ A_{r+e_1},\ B_{r+e_1+e_2},\
 A_{r+e_2},\ B_{r+e_2}.
\]
The $x,y,z$ bonds from $A_r$ border the respective pairs
$\{r,r-e_2\},\{r,r-e_1\},\{r-e_1,r-e_2\}$, which have distinct
directions and identify $r$ for $L\ge4$.

In any flux-commuting state, conjugation by a reversed flux kills
the expectation of a single spin. It also kills a two-spin expectation
unless the two labels specify the same bond. This remains true at
arbitrary evolution times for the two spins because each flux commutes
with $H$. On the generic event, if $P_E$ is any energy projection then
$P_E\sigma_i^\alpha P_E=0$ by the scalar action of a reversed flux.
In the finite-volume spectral expansion of the autocorrelation the
Ces\`aro mean retains only equal energies. Those terms vanish by this
compression, proving the time-average assertion in
Theorem~\ref{th:overlap}.

For the equal-time overlap write $c_e=\Tr(\rho B_e)$. Expanding the
product state gives $\langle Q\rangle=0$ and
\[
 9N^2\langle Q^2\rangle
 =\sum_{i,j,\alpha,\beta}\big(\Tr(\rho\,\sigma_i^\alpha
                  \sigma_j^\beta)\big)^2
 =3N+2\sum_e c_e^2 .
\]
The surviving terms are real, coming from identities and the two
orientations of each bond. At a given site $i$ the three incident
exchanges anticommute pairwise. With $s_i=\sum_{e\ni i} c_e^2$ the
operator $\sum_{e\ni i}c_eB_e$ has square $s_i I$ and expectation
$s_i$. Thus $s_i\le\sqrt{s_i}$ and $2\sum_e c_e^2\le N$. This proves
both second moment bounds.

The $3N$ replica products in $3NQ$ commute, since even at a common
site the two Pauli signs cancel. We use the independent-class method
of Janson \cite[Theorem~2.1]{Jan}. Color their labels so that in each
class the reversed face pairs are disjoint. Each face occurs in twelve
labels, so a label conflicts with at most $2\cdot11$ others and 23
colors suffice by greedy coloring. Within a color, every nonempty
product has expectation zero by conjugation in the first replica with
a flux reversed exactly once. Expanding the joint sign projectors
therefore gives independent uniform signs within that color.
For the sum $Y_j$ of the $n_j$ signs in class $j$, H\"older's
inequality, with empty classes allowed, gives
\[
 \langle e^{t3NQ}\rangle
 \le\prod_{j=1}^{23}\langle e^{23tY_j}\rangle^{1/23}
 =\prod_{j=1}^{23}(\cosh(23t))^{n_j/23}
 \le e^{23(3N)t^2/2}.
\]
Taking $t=u/23$ for the upper tail and applying the same estimate
to $-Q$ proves Theorem~\ref{th:overlap}.

\begin{corollary}[Excited rank without a power law]\label{cor:rank}
For independent identically distributed atomless bonds with zero in
the support, almost surely for every $\epsilon>0$,
$\liminf_{L\to\infty}D((0,\epsilon])/N>0$ under any coupling of sizes.
\end{corollary}

\begin{proof}
For a unit ground vector $\psi$, the vectors $\sigma_{A_r}^z\psi$
have distinct flux patterns on the generic event, each different from
the ground pattern. In cells with both outgoing $x,y$ magnitudes at
most $\epsilon/8$, the excess energy expectation is at most
$2(|J_{x,r}|+|J_{y,r}|)\le\epsilon/2$. Thus projection onto excess
energies in $(0,\epsilon]$ retains at least half the squared norm.
These projections are still orthogonal by flux. The fraction of such
cells has mean $p(\epsilon/8)^2>0$ and variance at most $1/(4L^2)$
by independence. Chebyshev's inequality and summability give almost
sure convergence to the mean. Intersect over positive rational
thresholds and use monotonicity.
\end{proof}

The time average above is taken at fixed size. No exchange of time
and volume limits follows. The overlap bounds concern equal-time
spin observables and do not classify topological order.

\section{Why the limiting covariance is nonsingular}\label{sec:dimer}

Each $F_\beta$ is additive on sums acting on separate tensor factors
and is 1-Lipschitz in operator norm. The product eigenbasis gives
additivity. For the norm bound, min--max moves each ordered eigenvalue
by at most the perturbation norm, and the free energy is increasing in
the eigenvalues and equivariant under a common shift. Both arguments
include $\beta=\infty$.

Fix a unit vector $v\in\R^q$. Replacing one bond by an independent
copy changes $v\cdot F$ by at most $\sqrt q\,|J-J'|$. The variance
of a function of independent inputs is bounded by half the sum of
mean squared changes under individual replacements. Indeed, expose
the inputs one by one. Each Doob difference is the conditional mean,
given inputs through that step, of the function minus its average
over the current input with all others held fixed. Jensen's inequality
and orthogonality give the sum of expected single-input conditional
variances, equal to the stated replacement bound. With $3L^2$ bonds
this gives the upper bound in Theorem~\ref{th:clt}.

For the lower bound, consider the vector $f(t)$ of free energies of
an isolated $z$ dimer with coupling $t$. Its two eigenvalues $\pm t$
each have multiplicity two, so
\[
 f_\beta(t)=-\beta^{-1}\log(4\cosh(\beta t)),\qquad
 f_\infty(t)=-|t| .
\]
The smallest eigenvalue $\lambda$ of $\Cov(f(J))$ is positive.
Otherwise $v\cdot f(J)$ would be constant almost surely for some unit
$v$. The atomless law of $|J|$ puts positive mass on a compact interval
inside $(0,\infty)$. The resulting set of constancy has an accumulation
point there, so real analyticity gives constancy on the whole positive
half-line. Differentiating yields a zero linear combination of
$\tanh(\beta x)$ for the finite inverse temperatures and of $1$ if
$\infty$ is present. Subtract the limit at infinity and multiply by
$e^{2\beta_{\min}x}$ for the smallest finite inverse temperature.
As $x\to\infty$, the only surviving term is $-2$ times its coefficient.
Eliminating these coefficients successively and then the constant term
forces $v=0$.

Condition on all $x,y$ bonds, denoting this information by $\mathcal G$.
For each cell $r$ let $g_r(t)$ be the conditional mean of $v\cdot F$
with $J_{z,r}$ fixed at $t$, integrating the other $z$ bonds.
Under this conditional law the centered $g_r(J_{z,r})$ are projections
onto mutually orthogonal spaces of centered single-variable functions.
Hence
\[
 \Var(v\cdot F\mid\mathcal G)\ge\sum_r\Var_t g_r(t),
\]
where $t$ has the bond law. Whenever all four $x,y$ bonds touching
this dimer have magnitude at most $\delta_*=\sqrt{\lambda}/(8\sqrt q)$,
deleting them changes $g_r$ by at most $4\sqrt q\,\delta_*$ uniformly.
After deletion, tensor additivity gives $v\cdot f(t)$ plus a constant.
Taking distance in $L^2$ to the constants gives
\[
 \sqrt{\Var_t g_r(t)}\ge\sqrt{\lambda}-4\sqrt q\,\delta_*
 =\sqrt{\lambda}/2 .
\]
Each such event has probability $p(\delta_*)^4$. Averaging and using
total variance proves the lower bound with
$c_*=p(\delta_*)^4\lambda/4>0$. Independence between the dimer events
is unnecessary. It remains to prove convergence of the covariances
and of the laws.

\appendix
\section{A tile comparison for the centered energy}\label{app:tiles}

Only independence with a common law and a finite second moment are
needed here. We prove a variance estimate that allows us to compare
the centered torus energy with a sum of independent square energies.
The point of centering before comparison is that a boundary of length
$m$ can change the mean by the same order as the fluctuations in an
$m$-square.

Group the three bonds from $A_r$ into one independent vector $\xi_r$.
In representatives $\{1,\ldots,L\}^2$ take $\lfloor L/R\rfloor^2$
disjoint complete squares of dyadic side $R\le L$ in a regular grid.
On each square take the free Hamiltonian, retaining precisely the
bonds whose two cells are inside with no periodic wrap. In particular
a square of side $L$ has open boundaries. Write
$\ell(R)=\log(2+\log R)$. The constants $C,c$ in this appendix may
change from line to line.

\begin{lemma}[Variance of cutting the torus]\label{lem:tiles}
For a fixed $\beta\in(0,\infty]$ let $W$ be $F_\beta(H)$ minus the
sum of $F_\beta$ over the free squares. Then
\[
 \Var W\le C L^2\big(\ell(R)^{-1}+R/L\big).
\]
\end{lemma}

\begin{proof}
Up to a deterministic constant we may give the leftover cells idle
spins and write $W$ as a difference of two free energies on the full
space. Fix one complete square $Q_0$. First expose all variables
outside it. Then expose the cells of $Q_0$ recursively, listing
the four children of each dyadic square consecutively down to single
cells. Write $\mathcal F_i$ for the resulting filtration with
$\mathcal F_0$ the exterior information, and $d_i$ for the Doob
differences of $W$ inside $Q_0$. In sums indexed by squares we
identify each cell with its exposure index.

\paragraph{Cancellation on every subsquare.}
For a dyadic subsquare $D\subseteq Q_0$ of side $m$ erase, from
both Hamiltonians, all bonds meeting $D$ except bonds entirely inside
the core obtained by deleting two layers from its boundary. The core
may be empty. Its internal Hamiltonian is the same on both sides,
away from tile cuts and periodic seams. It acts on a separate tensor
factor and cancels by additivity. Every other remaining bond avoids
$D$, so the modified difference is independent of its inputs and
has zero Doob increment across $D$ by product independence.

The change in $W$ is bounded by a sum $S_D$ of absolute couplings of
the erased bonds with multiplicities at most two. There are $O(m)$
such terms, including possible wraps, so $\E S_D\le Cm$ and
$\Var S_D\le Cm$. The absolute increment across $D$ is bounded by
the sum of the conditional means of $S_D$ just before and just after
the square. Each conditional mean has variance bounded by $\Var S_D$
under the full law. Chebyshev's inequality gives a fixed $B_0$ with
\begin{equation}\label{eq:tail}
 \Prob\left(\left|\sum_{i\in D}d_i\right|>B_0m\right)\le C/m .
\end{equation}

\paragraph{Moment bounds.}
Let $W^{(i)}$ replace $\xi_i$ by an independent copy $\xi_i'$.
Then $d_i=\E[W-W^{(i)}\mid\mathcal F_i]$, with
\[
 |W-W^{(i)}|\le A_i:=2\big(\norm{\xi_i}_1+\norm{\xi_i'}_1\big).
\]
In particular $\E[d_i^2\mid\mathcal F_{i-1}]\le C$ deterministically
because the resampled cell and its copy are independent of the past.

Off a fixed rim of width four in $Q_0$, isolate the square of radius
two in maximum norm around cell $i$ by deleting crossing bonds from
both Hamiltonians. The inside cancels as before. All bonds depending
on $\xi_i$ lie inside, so the modified difference is unchanged by
resampling that cell. Thus $|W-W^{(i)}|$ is also bounded by $B_i$,
twice the sum of erased absolute couplings counted in both systems.
This uses a bounded number of bonds, none from cell $i$, so $B_i$
is independent of $A_i$ and has bounded second moment. Jensen's
inequality yields
\[
 \E d_i^4\le\E\min(A_i,B_i)^4\le\E A_i^2\,\E B_i^2\le C
 \qquad\text{off the rim}.
\]

\paragraph{Comparing two halves.}
Put $T_R=R^{1/4}$ and define the truncated conditional moments
\[
 q_i=\E[d_i^2\id_{\{|d_i|\le T_R\}}\mid\mathcal F_{i-1}],
 \qquad v=R^{-2}\sum_{i\in Q_0}\E q_i .
\]
Here $0\le q_i\le C$. Orthogonality gives
\begin{equation}\label{eq:loss}
 0\le R^{-2}\E\Var(W\mid\mathcal F_0)-v
 \le C(T_R^{-2}+R^{-1}).
\end{equation}
Indeed use the fourth moments off the rim and discard the full
variances of the $O(R)$ rim sites.

At each dyadic side $2\le m\le R$ choose uniformly one of the
$m$-squares partitioning $Q_0$, independently of the disorder, and
announce its position initially. Write $A,D'$ for the averages of the
$q_i$ over the first two and last two children in exposure order.
Then
\begin{equation}\label{eq:tel}
 \E[(A+D')/2]=v,\qquad
 \sum_m\Delta_m\le C,\qquad \Delta_m=\E(A-D')^2.
\end{equation}
In fact, for each fixed realization of the field $(q_i)$, refining
the square average to two half averages increases the spatial average
of the squares of these averages by $(A-D')^2/4$ within the square.
Refining further to the four children can only increase it again.
Average over positions and telescope from $Q_0$ down to the cells,
where the final spatial mean of $q_i^2$ is bounded.

\paragraph{A change of measure in the second half.}
We show that if $v\ge1/\ell(R)$ and $R$ is sufficiently large, then
\begin{equation}\label{eq:delta}
 \Delta_m\ge c e^{-C/v}\qquad(\sqrt R\le m\le R).
\end{equation}
This holds immediately when $\Delta_m\ge v^2/4$, since $v\le C$.
Otherwise $\E A\ge3v/4$ by \eqref{eq:tel} and Cauchy--Schwarz.
The event $U=\{A\ge v/2\}$ is known by the midpoint and has probability
at least $cv^2$ because $\E[A\id_U]\ge v/4$ and $\E A^2\le C$.

The aim is to give the last half a positive drift. Its actual
increment is usually of order at most $m$ by \eqref{eq:tail}. If the
conditional second moments there stay large, the normalization of
the tilted measure suppresses such increments. This forces a lower
bound on the probability that $D'$ is small even when $A$ is large.

Let $\lambda=K/v$ and $u=\lambda/m$ for a fixed large $K$, so
$uT_R\le K\ell(R)R^{-1/4}=o(1)$. Use $g(x)=e^x$ for $x\le1$
and $g(x)=1+x$ otherwise. Elementary Taylor bounds give
\[
 1+x+cx^2\id_{\{|x|\le1\}}\le g(x)\le e^x,\qquad
 g(x)^2\le1+2x+Cx^2 .
\]
For the second half $I$ of the chosen square set
\[
 M=\prod_{i\in I}
 \frac{g(ud_i)}{\E[g(ud_i)\mid\mathcal F_{i-1}]} .
\]
The denominators are at least $1+cu^2 q_i$ and each ratio has
conditional mean one and conditional second moment at most
$1+Cu^2$, by the deterministic conditional variance bound.
Successive conditioning gives
\[
 \E[M\id_U]=\Prob(U),\qquad \E M^2\le e^{C\lambda^2}.
\]
Applying \eqref{eq:tail} to the two children composing $I$ shows
that $|\sum_{i\in I}d_i|\le B_0m$ except on an event of probability
at most $C/m$. Its contribution to $\E M$ is at most
$CR^{-1/4}\exp(CK^2\ell(R)^2)$ by Cauchy--Schwarz. This is
$o(\ell(R)^{-2})$, hence at most $\Prob(U)/4$ for large $R$.
Elsewhere, using $\sum_{i\in I}q_i=m^2D'/2$ and $u^2q_i=o(1)$,
\[
 \log M\le \lambda B_0-c\lambda^2 D'.
\]
When $D'\ge v/4$ this is at most $-\log4$ by choosing $K$ large
enough, uniformly for $v\le C$. Otherwise $M\le e^{\lambda B_0}$.
Splitting $\E[M\id_U]$ into these parts gives
\[
 \Prob(U,\ D'<v/4)\ge\tfrac12 e^{-\lambda B_0}\Prob(U).
\]
On this event $(A-D')^2\ge v^2/16$, so
$\Delta_m\ge cv^4 e^{-KB_0/v}$, proving \eqref{eq:delta}.

\paragraph{Summing the scales.}
There are at least $(\log_2 R)/2$ dyadic scales in \eqref{eq:delta}.
Thus \eqref{eq:tel} gives $\log R\le C e^{C/v}$ and
$v\le C/\ell(R)$. The same upper bound holds directly if
$v<1/\ell(R)$, and increasing $C$ covers bounded sizes.
Equation~\eqref{eq:loss} now gives
$\E\Var(W\mid\mathcal F_0)\le CR^2/\ell(R)$ for each complete tile.
Apply the independent-input variance bound from
Section~\ref{sec:dimer} to complete tiles as blocks and to leftover
cells individually. Each leftover cell costs at most a constant by
resampling and there are fewer than $2LR$ of them. This proves the
lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:clt}]
Write $X_L=(F-\E F)/L$. Let $Y_{L,R}$ be the sum of the centered free
tile vectors divided by $L$. For a single free tile with energy vector
$F_R^{\rm free}$, put $V_R=R^{-2}\Cov(F_R^{\rm free})$.
By Lemma~\ref{lem:tiles} and independence of tiles,
\[
 \E\norm{X_L-Y_{L,R}}^2\le C(\ell(R)^{-1}+R/L),\qquad
 \Cov(Y_{L,R})=\left(\frac{R\lfloor L/R\rfloor}{L}\right)^2 V_R .
\]
Both normalized vectors have bounded second moments by resampling,
as does the normalized single tile. Cauchy--Schwarz applied to the
difference of covariances yields
\[
 \norm{\Cov(X_L)-V_R}\le C\big(\ell(R)^{-1/2}+\sqrt{R/L}\big).
\]
Compare two dyadic tile sizes via the same $X_L$ and send $L$ to
infinity. This makes $(V_R)$ Cauchy along dyadic sizes with limit
$\Sigma$ and $\norm{V_R-\Sigma}\le C/\sqrt{\ell(R)}$. Choosing dyadic
$R$ comparable to $\sqrt L$ proves the stated rate. The lower bound
of Section~\ref{sec:dimer} passes to the limit.

For fixed $R$, the ordinary multivariate central limit theorem for
independent identically distributed vectors of finite second moment
gives $Y_{L,R}\Rightarrow\mathcal N(0,V_R)$ as $L\to\infty$, since
$R\lfloor L/R\rfloor/L\to1$. For any bounded 1-Lipschitz test function
the expectation error from replacing $X_L$ by $Y_{L,R}$ is bounded
by $(\E\norm{X_L-Y_{L,R}}^2)^{1/2}$. First take $L\to\infty$ and then
dyadic $R\to\infty$. Continuity of Gaussian laws in the covariance
and the bounded Lipschitz criterion for weak convergence give the
claimed limit.
\end{proof}

\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}